\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.3in,textheight=8.9in,
  hcentering,top=1.0in,headheight=14pt,headsep=16pt,footskip=27pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,microtype,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  allbordercolors={0 0 0},
  pdftitle={Balanced Coset-State Monogamy of Entanglement with Optimal Half-Per-Qubit Exponent},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Quantum cryptography, monogamy of entanglement, coset states, noncommutative moments, semidefinite programming},
  pdfkeywords={monogamy of entanglement, coset states, complementary search, noncommutative moment bounds, threshold vector splitting, pairwise overlap barrier, two-copy frame}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Cfield}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\spn}{\operatorname{span}}

\newcommand{\vvec}{\operatorname{vec}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\comp}{\mathrm{comp}}
\newcommand{\Four}{\mathrm{Four}}
\newcommand{\full}{\mathrm{full}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\gbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!2}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\braket}[2]{\langle#1|#2\rangle}
\newcommand{\ketbra}[2]{|#1\rangle\langle#2|}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexlink}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \vspace*{-1.8em}
    \parbox{0.82\linewidth}{\centering\Large\bfseries\@title\par}\par
    \vspace{0.7em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \vspace{0.35em}
    \@date
  \end{center}}
\makeatother

\title{Balanced Coset-State Monogamy of Entanglement with Optimal Half-Per-Qubit Exponent}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{2027-01-03}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
In the balanced complementary coset-state monogamy game on $n = 2h$ qubits, we prove that the optimal winning probability satisfies $p_{\comp} \le 2^{-n/2 + \sqrt{n/2} + 5}$. The resulting exponent of $1/2$ per qubit is optimal even with arbitrary prior entanglement.
The referee draws a uniform $h$-dimensional subspace $A \le \Ftwo^n$ and, given the subspace, independent uniform cosets $x \in \Ftwo^n/A$ and $z \in \Ftwo^n/A^\perp$. An arbitrary channel splits $\ket{A_{x,z}}$ between two players before the referee announces $A$. The players must then recover $x$ and $z$, respectively, by local measurements without communication.
Previous upper bounds by Schleppy and Soljanin and by Beigi and Tomamichel give an exponent of $1/4$. To reach $1/2$, we use a convex threshold to split a single vector independent of the subspace. We bound the first player's chance of recovering the computational coset on one part and the second player's chance of recovering the phase coset on the other. Both estimates use high moments of noncommuting operators summed over random cosets.
When both players must recover both cosets, the exact value is $p_{\full} = 2/(2^{n/2}+1)$. Averaging cross-coset overlaps gives only exponent $1/4$, and the two-copy frame relaxation has value~$1$.
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

A single measurement in the computational basis gives Bob a point in the right coset but erases the phase that Charlie needs. Measuring in the Fourier basis reverses their fortunes. How often can both players be right if they must divide the state before learning which subspace defines the cosets?

In the game of Coladangelo, Liu, Liu, and Zhandry~\cite{CLLZ21}, the referee uses $n = 2h$ qubits. A uniform $h$-dimensional subspace $A \le \Ftwo^n$ and two independent uniform coset labels $x \in \Ftwo^n/A$, $z \in \Ftwo^n/A^\perp$ determine the state
\[
  \ket{A_{x,z}} = 2^{-h/2} \sum_{v \in A} (-1)^{v \cdot z} \ket{v + x}.
\]
A channel splits $\ket{A_{x,z}}$ between Bob and Charlie before the referee announces $A$. The players may share arbitrary prior entanglement. Once they learn $A$, they measure locally without communicating. Bob must identify the computational coset $x \in \Ftwo^n/A$ and Charlie the phase coset $z \in \Ftwo^n/A^\perp$. Coladangelo, Liu, Liu, and Zhandry~\cite{CLLZ21} conjectured exponential decay of the optimal joint success probability $p_{\comp}$ in $n$. Culf and Vidick~\cite{CV22} proved this conjecture, with a rate of approximately $0.114223$ per qubit.

For balanced $h$-planes, Schleppy and Soljanin~\cite[Theorem~1]{SS25} obtained the $1/4$-per-qubit decay exponent, and Beigi and Tomamichel~\cite[Appendix~B, Corollary~14, pp.~29--30]{BT26} proved the explicit bound $p_{\comp} \le 2^{-h} + 2^{-h/2}$ with the same $1/4$ exponent. Yet a single measurement made before the announcement lets \emph{both} players recover \emph{both} cosets with probability $2/(2^h+1) \asymp 2^{-n/2}$, the unentangled optimum of Schleppy and Soljanin~\cite[Theorem~2]{SS25}. We close the gap between $1/4$ and $1/2$ identified in~\cite[pp.~29--30]{BT26}: even with entanglement and only one answer required from each player, the exponent is one half.

The loss that leads to $1/4$ occurs even for subspaces that meet only at zero.
Consider two questions $A$ and $A'$. If we retain only Bob's label for the first question and Charlie's for the second, summing over the other labels gives the referee projections $\Pi^{\comp}_{x+A} = \sum_{i \in x+A}\ketbra{i}{i}$ and $\Pi^{\Four}_{z+(A')^\perp} = \sum_{j \in z+(A')^\perp}\ketbra{\widehat{j}}{\widehat{j}}$. Their overlap depends only on the intersection:
\[
  \bigl\|\Pi^{\comp}_{x+A}\,\Pi^{\Four}_{z+(A')^\perp}\bigr\| = \sqrt{\frac{|A \cap A'|}{2^h}}.
\]
For $n = 4$ ($h = 2$, $L = 4$), fix one of the $35$ planes in $\Ftwo^4$. The intersection size $|A \cap A'|$ takes the values $1, 2, 4$ with respective counts $16, 18, 1$. Even the $16$ planes with the smallest intersection ($|A \cap A'| = 1$) have overlap $1/\sqrt{4} = 1/2$. For general $h$ and uniform $A'$,
\[
  2^{-h/2} \le \E_{A'}\!\left[\sqrt{\frac{|A \cap A'|}{2^h}}\right] \le \sqrt{\frac{2}{2^h + 1}}.
\]
The mean overlap is therefore of order $2^{-h/2} = 2^{-n/4}$, whereas the winning probability decays at the exponential rate of $2^{-n/2}$. The two-copy frame gives a different obstruction. Its objective $\max_{\rho \succeq 0,\, \Tr\rho = 1} \Tr(F\rho)$, which tests agreement of the two basis labels, attains $1$ on a maximally entangled state whose marginals are both $I/2^n$.

Our proof works with one question at a time. We represent the state before the announcement by a single tripartite unit vector $u$. The key is that we can test different parts of this vector against different players.
\begin{enumerate}
  \item \emph{Where to split.} We minimize $\Phi(S) = 2^h \Tr S + \sum_{i \in \Ftwo^n} \Tr(R_i - S)_+$ over $S \succeq 0$, where $R_i$ are Bob's unnormalized computational states. The minimizer gives a decomposition $u = u_0 + u_1$. On $u_0$, each of Bob's computational states is bounded by $L^{-1}$ times a common operator of bounded trace, where the denominator is the number of cosets. On $u_1$, Charlie's Fourier states satisfy the corresponding $L^{-1}$ bound. The same split works for every question.
  \item \emph{How to bound one guess.} A scalar power-mean inequality of order $k \approx 2\sqrt{h}$ lets us remove the $A$-dependent measurement from each term. We are left with the norm of a $k$-th moment, $\bigl\|\E_A \sum_{a \in \Ftwo^n/A} S_a^k\bigr\|$, where each coset sum groups the operators for a single answer. We write the operator inside the norm as an average of sums of ordered products under linear constraints. Tracking partial syndromes keeps the factors in order.
\end{enumerate}
For uniform $A$, the norm of this $k$-th moment is at most $2^{-(k-1)h}$ times a subspace count. Only the root of that count enters the guessing bound, and this root is subexponential in the number of qubits. We obtain the $1/2$-per-qubit rate by taking $k$-th roots and adding the contributions of $u_0$ and $u_1$ in the acceptance seminorm.

\subsection{Two search games on the same state}
\label{sec:statements}

The games differ only in which labels each player must return. In both, we write $n = 2h \ge 2$, $L = 2^h$, $D = L^2 = 2^n$, and $G = \Ftwo^n$. The binary inner product on $G$ is $u \cdot v = \sum_{r=1}^n u_r v_r \pmod 2$. The referee draws $A \le G$ uniformly from the $h$-dimensional subspaces ($h$-planes) of $G$, with no restriction on $A \cap A^\perp$. Given $A$, the referee samples $x \in G/A$ and $z \in G/A^\perp$ independently and uniformly and prepares
\[
  \ket{A_{x,z}} = L^{-1/2} \sum_{v \in A} (-1)^{v \cdot z} \ket{v + x} \in \Cfield^D,
\]
using arbitrary representatives of $x$ and $z$. Changing representatives affects $\ket{A_{x,z}}$ only by a global sign $\pm 1$, so the projector $\ketbra{A_{x,z}}{A_{x,z}}$ depends only on $(x,z)$. For fixed $A$, distinct computational cosets have disjoint supports. Within one support the characters of $A$ are orthogonal, so $\{\ket{A_{x,z}} : x \in G/A,\, z \in G/A^\perp\}$ is a real orthonormal basis of $\Cfield^D$.

The adversary chooses local Hilbert spaces $\mathcal{H}_B, \mathcal{H}_C$ and a completely positive trace-preserving (CPTP) map $\Phi : \mathcal{L}(\Cfield^D) \to \mathcal{L}(\mathcal{H}_B \otimes \mathcal{H}_C)$. The channel acts before $A$ is disclosed and its output includes any pre-shared entanglement. For each announced $h$-plane $A$, the players apply local POVMs $\{B^A_{\alpha}\}$ on $\mathcal{H}_B$ and $\{C^A_{\beta}\}$ on $\mathcal{H}_C$ without communicating. We group outcomes by coset class, so every representative of a correct class is accepted.
\begin{itemize}
  \item In \emph{complementary search}, Bob outputs a class $x' \in G/A$ and Charlie outputs a class $z' \in G/A^\perp$; they win if $(x',z') = (x,z)$. By Fourier symmetry, exchanging Bob's and Charlie's roles yields the same supremum winning probability $p_{\comp}$.
  \item In \emph{simultaneous full search}, Bob and Charlie each output a full pair $(x', z') \in (G/A) \times (G/A^\perp)$; they win if both players output $(x,z)$. Denote the supremum winning probability by $p_{\full}$.
\end{itemize}
Both suprema range over arbitrary finite- or infinite-dimensional $\mathcal{H}_B, \mathcal{H}_C$ in the spatial tensor product model, all splitting channels $\Phi$, and all local $A$-dependent POVMs.

For integers $0 \le b \le a$, let $\gbin{a}{b} = \prod_{i=0}^{b-1} \frac{2^a - 2^i}{2^b - 2^i}$ denote the binary Gaussian binomial coefficient counting $b$-planes in $\Ftwo^a$ (with $\gbin{a}{0} = 1$ and $\gbin{a}{b} = 0$ outside $0 \le b \le a$).

\begin{theorem}[Optimal half-per-qubit exponent for balanced complementary search]
\label{thm:main}
Let $n = 2h \ge 2$ and $L = 2^h$. For every integer $1 \le k \le n + 1$, define
\begin{equation}
\label{eq:pj-Tk}
  p_j =
  \begin{cases}
    \displaystyle \prod_{i=0}^{j-1} \frac{L - 2^i}{D - 2^i}, & 0 \le j \le h, \\[1.0em]
    0, & h < j \le n,
  \end{cases}
  \qquad\qquad
  T_k = \sum_{j=0}^{k-1} \gbin{k-1}{j}\, p_j\, L^{-(k-1-j)}.
\end{equation}
Then the optimal winning probability $p_{\comp}$ of the balanced complementary coset-state monogamy game satisfies
\begin{equation}
\label{eq:main-bound}
  \frac{2}{L + 1} \le p_{\comp} \le \min\Bigl\{1,\; (\sqrt{5}+1)^2\, T_k^{1/k}\Bigr\}.
\end{equation}
In particular, selecting $k = \lfloor 2\sqrt{h} \rfloor + 1$ yields the explicit bound
\begin{equation}
\label{eq:explicit-exp}
  p_{\comp} \le 2^{-h + \sqrt{h} + 5} = 2^{-n/2 + \sqrt{n/2} + 5}.
\end{equation}
Consequently, $\lim_{n \to \infty} -\frac{1}{n} \log_2 p_{\comp} = \frac{1}{2}$: neither search game admits entangled strategies with any decay exponent strictly smaller than $1/2$ per input qubit.
\end{theorem}

The lower bound $2/(L+1)$ in~\eqref{eq:main-bound} comes from solving the more demanding game exactly for every even $n \ge 2$.

\begin{proposition}[Exact value of simultaneous full search]
\label{prop:full}
For every $n = 2h \ge 2$ and $L = 2^h$,
\[
  p_{\full} = \frac{2}{L + 1} \le p_{\comp}.
\]
The upper bound holds for arbitrary entangled strategies, and the matching lower bound is attained identically for every subspace $A$ and every coset pair $(x,z)$ by a single, unentangled Pauli-covariant measurement applied before $A$ is revealed.
\end{proposition}

The next proposition isolates the losses in the two relaxations described above.

\begin{proposition}[Pairwise-overlap scale and two-copy frame SDP]
\label{prop:obstructions}
Let $n = 2h \ge 2$, $L = 2^h$, and $D = L^2$.
\begin{enumerate}
  \item \emph{Cross-coset pairwise overlaps.} For any two $h$-planes $A, A' \le G$ with $j = \dim(A \cap A')$ and any classes $x \in G/A$, $z \in G/(A')^\perp$,
  \[
    \bigl\|\Pi^{\comp}_{x+A}\,\Pi^{\Four}_{z+(A')^\perp}\bigr\| = \sqrt{\frac{2^j}{L}},
    \qquad
    L^{-1/2} \le \E_{A'}\bigl\|\Pi^{\comp}_{x+A}\,\Pi^{\Four}_{z+(A')^\perp}\bigr\| \le \sqrt{\frac{2}{L+1}}.
  \]
  \item \emph{Two-copy frame spectrum and SDP.} The averaged two-copy coset frame
  \[
    F = \E_A \sum_{x \in G/A,\, z \in G/A^\perp} \bigl(\ketbra{A_{x,z}}{A_{x,z}}\bigr)^{\otimes 2}
  \]
  is simultaneously diagonalized in the normalized Pauli-vectorization basis with eigenvalues $1$ (multiplicity $1$), $u = \frac{1}{L+1}$ (multiplicity $2(D-1)$), $v = \frac{L-1}{(L+1)(D/2-1)}$ (multiplicity $(D-1)(D/2-1)$), and $0$ (multiplicity $(D-1)D/2$), merging $u = v = 1/3$ when $n = 2$. In particular, the primal/dual frame SDP satisfies
  \[
    \max_{\rho \succeq 0,\, \Tr\rho = 1} \Tr(F\rho) = \min_{t I \succeq F} t = 1,
  \]
  attained by the maximally entangled projector $P = \ketbra{w_{0,0}}{w_{0,0}}$ (whose one-copy marginals are both $I/D$), while on the orthogonal complement $I - P$ the optimum is exactly $u = 1/(L+1)$.
\end{enumerate}
\end{proposition}

\subsection{Comparison with earlier monogamy bounds}
\label{sec:prior}

Table~\ref{tab:prior} distinguishes bounds for complementary search from those for a common answer. The distinction matters even when the referee sends the same state.

\begin{table}[t]
\centering
\small
\caption{Bounds for balanced coset states ($n = 2h$ qubits, rate $1/2$) and related games. Numerical entries give lower bounds on the decay rate per input qubit, $-\lim_{n\to\infty} \frac{1}{n}\log_2 p$.}
\label{tab:prior}
\begin{tabularx}{\linewidth}{@{}L{3.5cm} L{3.6cm} L{2.4cm} Y@{}}
\toprule
Reference & Task or model & Exponent & Guarantee \\
\midrule
TFKW~\cite{TFKW13} (Thm.~4) & Basis-choice full search & $1/2$ on spreads & Averaging over $\mathrm{GL}(n,\Ftwo)$ gives the upper bound in Proposition~\ref{prop:full}. \\
\addlinespace[3pt]
CLLZ~\cite{CLLZ21} & Complementary search & Conjectured $>0$ & Posed the monogamy conjecture. \\
\addlinespace[3pt]
Culf--Vidick~\cite{CV22} & Complementary search & $\approx 0.114223$ & First exponential bound, via a reduction to BB84. \\
\addlinespace[3pt]
BQSY~\cite{BQSY24} & Three-message parallel repetition & Computational & Tight repetition for efficient adversaries. \\
\addlinespace[3pt]
Schleppy--Soljanin~\cite{SS25} (Thms.~1--2) & $(n,k)$ coset search, $k = n/2$ & $1/4$ entangled; $1/2$ unentangled & The $1/4$ bound allows entanglement. The unentangled extended game has value $2/(L+1)$. \\
\addlinespace[3pt]
Behera--Cakan--Goyal~\cite{BCG26} (Thm.~20) & Coset parity & Decisional & Both players predict the same bit. \\
\addlinespace[3pt]
Beigi--Tomamichel~\cite{BT26} (App.~B, Cor.~14) & Complementary search & $1/4$ & Upper bound $2^{-h} + 2^{-h/2}$; pp.~29--30 discuss the gap between $1/4$ and $1/2$. \\
\addlinespace[3pt]
This paper & Complementary and full search & $1/2$ (optimal) & $p_{\comp} \le 2^{-n/2 + \sqrt{n/2} + 5}$ and $p_{\full} = 2/(2^{n/2}+1)$. \\
\bottomrule
\end{tabularx}
\end{table}

Beigi and Tomamichel~\cite[Appendix~B, eq.~(162) and Corollary~14]{BT26} use the same distribution and timing: a uniform $h$-plane $A \le \Ftwo^{2h}$, uniform $x \in G/A$ and $z \in G/A^\perp$, a split before the announcement, and local recovery of $x$ and $z$ after learning $A$. Their bound $p_{\comp} \le 2^{-h} + 2^{-h/2}$ gives exponent $1/4$. Theorem~\ref{thm:main} improves that exponent without restricting the splitting channel or the measurements.

For simultaneous full search the upper bound also follows by averaging the spread bound of Tomamichel, Fehr, Kaniewski, and Wehner~\cite[Theorem~4]{TFKW13}. The matching strategy attains the unentangled extended-game value of Schleppy and Soljanin~\cite[Theorem~2]{SS25} on every input, so entanglement does not improve the optimum ($p_{\full} = 2/(L+1)$). The redundancy exponent for unclonable encryption~\cite{BBC26,PW27} concerns recovery of a message rather than these two coset labels.

The proof of the complementary bound starts with the individual guessing tests. We first estimate a test under a domination hypothesis and then construct the decomposition that makes the hypothesis available. The full-search calculation and the explanation of the $1/4$ exponent are independent of this moment argument.

\section{Reduction to Marginal Hashing Tests}
\label{sec:reduction}

The channel must act before the question is known, but both players may tailor their measurements to it. Source replacement puts this asymmetry into the state and the tests: one state suffices for every question. The referee starts with
\[
  \ket{\Phi^+}_{RR'} = D^{-1/2} \sum_{i \in G} \ket{i}_R \ket{i}_{R'}
\]
and applies $\Phi$ to $R'$. The resulting state $\rho_{RBC} = (\mathrm{id}_R \otimes \Phi)(\ketbra{\Phi^+}{\Phi^+})$ is independent of $A$. Because $\ket{A_{x,z}}$ is real in the computational basis, transposition fixes $\ketbra{A_{x,z}}{A_{x,z}}$. Thus a measurement of $R$ in the basis $\{\ket{A_{x,z}}\}$ returns each $(x,z)$ with probability $1/D$ and prepares $\Phi(\ketbra{A_{x,z}}{A_{x,z}})$ on $BC$, exactly as in the original experiment.

For an upper bound we allow any density operator $\rho_{RBC}$ independent of $A$, dropping the marginal constraint $\rho_R = I/D$. For fixed measurements, the winning probability is linear in the state. The spectral decomposition of a trace-class density operator therefore reduces the bound to unit vectors $u \in \mathcal{H}_R \otimes \mathcal{H}_B \otimes \mathcal{H}_C$.

Even for infinite-dimensional $\mathcal{H}_B, \mathcal{H}_C$, finite sums of simple tensors are dense in the spatial tensor product. We can thus approximate $u$ in norm by unit vectors in finite-dimensional subspaces $\mathcal{H}_R \otimes \mathcal{H}_B^{(0)} \otimes \mathcal{H}_C^{(0)}$. Compressing the effects $\{B^A_x\}$ and $\{C^A_z\}$ to $\mathcal{H}_B^{(0)}$ and $\mathcal{H}_C^{(0)}$ preserves positivity and the resolution of the identity. It also preserves their joint statistics on each approximating vector. Since the acceptance effects are contractions, these probabilities converge to the probability for $u$, uniformly in the question. The bounds below do not depend on $\dim \mathcal{H}_B$ or $\dim \mathcal{H}_C$, so we may work with finite-dimensional $\mathcal{H}_B$ and $\mathcal{H}_C$.

Retaining just one answer turns the referee's measurement into a coset test in one of two bases. Write $\ket{\widehat{j}} = D^{-1/2} \sum_{i \in G} (-1)^{i \cdot j} \ket{i}$ for $j \in G$. For every $h$-plane $A \le G$ and classes $x \in G/A$, $z \in G/A^\perp$, we have
\begin{equation}
\label{eq:coarsen}
  \Pi^{\comp}_{x+A} := \sum_{z \in G/A^\perp} \ketbra{A_{x,z}}{A_{x,z}} = \sum_{i \in x+A} \ketbra{i}{i},
  \qquad
  \Pi^{\Four}_{z+A^\perp} := \sum_{x \in G/A} \ketbra{A_{x,z}}{A_{x,z}} = \sum_{j \in z+A^\perp} \ketbra{\widehat{j}}{\widehat{j}}.
\end{equation}
For the first equality, summing over $z \in G/A^\perp$ gives
\[
  \sum_{z \in G/A^\perp} \ketbra{A_{x,z}}{A_{x,z}}
  = L^{-1} \sum_{v,w \in A} \left(\sum_{z \in G/A^\perp} (-1)^{(v+w)\cdot z}\right) \ketbra{v+x}{w+x}
  = \sum_{v \in A} \ketbra{v+x}{v+x},
\]
since the pairing $(v,z) \mapsto (-1)^{v \cdot z}$ identifies $G/A^\perp$ with the character group of $A$. For the second, the Fourier coefficient is
\[
  \braket{\widehat{j}}{A_{x,z}}
  = (DL)^{-1/2} \sum_{v \in A} (-1)^{(v+x)\cdot j + v \cdot z}
  = (DL)^{-1/2} (-1)^{x \cdot j} \sum_{v \in A} (-1)^{v \cdot (j + z)},
\]
which vanishes unless $j + z \in A^\perp$, or equivalently $j \in z + A^\perp$. The $L$ orthonormal vectors $\{\ket{A_{x,z}} : x \in G/A\}$ thus span the $L$-dimensional space generated by $\{\ket{\widehat{j}} : j \in z + A^\perp\}$. This proves the second identity. Crucially, neither argument requires $A \cap A^\perp = \{0\}$.

For fixed local $A$-dependent POVMs $\{B^A_x\}_{x \in G/A}$ and $\{C^A_z\}_{z \in G/A^\perp}$, the joint acceptance effect on $\mathcal{H}_R \otimes \mathcal{H}_B \otimes \mathcal{H}_C$ is
\[
  M = \E_A \sum_{x \in G/A} \sum_{z \in G/A^\perp} \ketbra{A_{x,z}}{A_{x,z}} \otimes B^A_x \otimes C^A_z,
\]
where $0 \preceq M \preceq I$ by orthogonality of the referee's basis. Since $B^A_x \preceq I_B$ and $C^A_z \preceq I_C$, replacing either player's effect by the identity and using~\eqref{eq:coarsen} gives
\begin{equation}
\label{eq:marginal-dom}
  M \preceq M_B := \E_A \sum_{x \in G/A} \Pi^{\comp}_{x+A} \otimes B^A_x \otimes I_C,
  \qquad
  M \preceq M_C := \E_A \sum_{z \in G/A^\perp} \Pi^{\Four}_{z+A^\perp} \otimes I_B \otimes C^A_z.
\end{equation}
The inequalities in~\eqref{eq:marginal-dom} hold on the entire tripartite space, not just on states prepared by the channel. For any subnormalized vector $w \in \mathcal{H}_R \otimes \mathcal{H}_B \otimes \mathcal{H}_C$ we have both $\|M^{1/2} w\|^2 = \bra{w} M \ket{w} \le \bra{w} M_B \ket{w}$ and $\|M^{1/2} w\|^2 \le \bra{w} M_C \ket{w}$. After splitting $u = u_0 + u_1$, we will use $M_B$ on $u_0$ and $M_C$ on $u_1$. These are bounds on quadratic forms; no conditioning on a measurement outcome is involved.

\section{Noncommutative Moments for Random Linear Hashes}
\label{sec:moments}

Both $\bra{u_0} M_B \ket{u_0}$ and $\bra{u_1} M_C \ket{u_1}$ ask how well one player can guess a random coset. The measurement may depend on the $h$-plane $A \le G$. Our aim is to remove that measurement before estimating the average, while keeping the order of the factors in every matrix product. To this end, let $\{F_i\}_{i \in G}$ be positive semidefinite operators on a finite-dimensional Hilbert space with
\begin{equation}
\label{eq:F-hyp}
  \sum_{i \in G} F_i \preceq I, \qquad 0 \preceq F_i \preceq t I \quad (i \in G)
\end{equation}
for some $0 < t \le 1$. For an $h$-plane $A \le G$ and $a \in G/A$, write $S_a = \sum_{i \in a} F_i$. We will bound $\bigl\|\E_A \sum_{a \in G/A} S_a^k\bigr\|$ for every $1 \le k \le n + 1$. The $F_i$ need not commute, and the products $F_{i_1} \cdots F_{i_k}$ need not even be Hermitian.

\subsection{Ordered products under a fixed linear constraint}
\label{sec:constraint-prod}

In the expansion of $\sum_{a \in G/A} S_a^k$ the same-coset condition links the indices, whereas the product $F_{i_1} \cdots F_{i_k}$ fixes their order. We can enforce a linear condition on the indices by remembering just the part of each partial sum that the remaining indices can cancel.

\begin{lemma}[Ordered linear-constraint product bound]
\label{lem:constraint}
Let $\{F_i\}_{i \in G}$ satisfy~\eqref{eq:F-hyp}, and let $W \le \Ftwo^k$ be a linear subspace of dimension $r$. Write $(i_1, \dots, i_k) \in W \otimes G$ to mean that each of the $n$ binary coordinate vectors $(i_{1,m}, \dots, i_{k,m}) \in \Ftwo^k$ ($1 \le m \le n$) belongs to $W$. Then
\begin{equation}
\label{eq:constraint-bound}
  \left\| \sum_{(i_1,\dots,i_k) \in W \otimes G} F_{i_1} F_{i_2} \cdots F_{i_k} \right\| \le t^{k-r}.
\end{equation}
\end{lemma}

\begin{proof}
Let $H \in \Ftwo^{(k-r) \times k}$ be a full-row-rank parity-check matrix with kernel $W$, and denote its columns by $b_1, \dots, b_k \in \Ftwo^{k-r}$. A tuple $(i_1, \dots, i_k) \in G^k$ lies in $W \otimes G$ if and only if
\[
  \sum_{s=1}^k b_s \otimes i_s = 0 \in \Ftwo^{k-r} \otimes G.
\]
Reading the $F_{i_s}$ in order, we retain at cut $s \in \{0, 1, \dots, k\}$ the syndrome space
\[
  U_s := \spn(b_1, \dots, b_s) \cap \spn(b_{s+1}, \dots, b_k) \le \Ftwo^{k-r},
\]
where the empty span is $\{0\}$ and hence $U_0 = U_k = \{0\}$. The elements of $U_s \otimes G$ are exactly the sums $\sum_{r=1}^s b_r \otimes i_r$ that a prefix $(i_1,\dots,i_s)$ can produce and a suffix $(i_{s+1},\dots,i_k)$ can cancel.

For $s \in \{1, \dots, k\}$, the transition matrix $J_s$ has rows indexed by $a \in U_{s-1} \otimes G$ and columns by $c \in U_s \otimes G$. Its blocks are
\[
  (J_s)_{a,c} = \sum_{\substack{i \in G \\ c = a + b_s \otimes i}} F_i.
\]
Since $U_0 \otimes G$ and $U_k \otimes G$ contain only $0$, the product $J_1 J_2 \cdots J_k$ has a single block:
\[
  J_1 J_2 \cdots J_k
  = \sum_{(i_1,\dots,i_k) \in W \otimes G} F_{i_1} F_{i_2} \cdots F_{i_k}.
\]
Indeed, each admissible tuple $(i_1,\dots,i_k) \in W \otimes G$ determines one path of partial sums $a_s = \sum_{r=1}^s b_r \otimes i_r \in U_s \otimes G$ from $a_0 = 0$ to $a_k = 0$. Conversely, each choice of labels along a path in $J_1 \cdots J_k$ enforces $\sum_{s=1}^k b_s \otimes i_s = 0$ and contributes the factors $F_{i_1}, \dots, F_{i_k}$ in order. Even if several labels lead to the same next state, the block sum counts each choice once.

To estimate $\|J_s\|$, we distinguish which neighboring spans contain $b_s$. Write
\[
  f_s := \mathbf{1}\bigl[b_s \in \spn(b_{s+1}, \dots, b_k)\bigr], \qquad
  g_s := \mathbf{1}\bigl[b_s \in \spn(b_1, \dots, b_{s-1})\bigr].
\]
Fix a row $a \in U_{s-1} \otimes G$. Since $a \in \spn(b_1,\dots,b_{s-1}) \otimes G$, the next syndrome $c = a + b_s \otimes i$ belongs to $\spn(b_1,\dots,b_s) \otimes G$ for every $i \in G$. Thus $c$ lies in $U_s \otimes G$ precisely when $a + b_s \otimes i \in \spn(b_{s+1},\dots,b_k) \otimes G$. There are two cases, as $a$ already belongs to $\spn(b_s, b_{s+1}, \dots, b_k) \otimes G$.

If $f_s = 1$, then $b_s \in \spn(b_{s+1},\dots,b_k)$, so $a$ lies in $\spn(b_{s+1},\dots,b_k) \otimes G$ and every $i \in G$ yields a valid column $c \in U_s \otimes G$.
If $f_s = 0$, the class of $a$ modulo $\spn(b_{s+1},\dots,b_k) \otimes G$ determines the unique $i \in G$ for which $a + b_s \otimes i \in \spn(b_{s+1},\dots,b_k) \otimes G$.

For a fixed column $c \in U_s \otimes G$ the prefix plays the role of the suffix: every $i \in G$ enters $c$ if $g_s = 1$, whereas the prefix quotient determines a unique $i \in G$ entering $c$ if $g_s = 0$.

\begin{table}[ht]
\centering
\small
\caption{Transition-matrix structure and spectral norm bound $\|J_s\| \le t^{1-(f_s+g_s)/2}$ in Lemma~\ref{lem:constraint}.}
\label{tab:transitions}
\begin{tabular}{@{}cc L{8.2cm} c@{}}
\toprule
$f_s$ & $g_s$ & Block structure of $J_s$ & Norm bound \\
\midrule
$0$ & $0$ & One allowed block $F_i$ per row and per column, possibly zero & $t$ \\
$1$ & $0$ & Every $i \in G$ appears once per row; distinct rows have disjoint supports & $\sqrt{t}$ \\
$0$ & $1$ & Distinct columns have disjoint supports; every $i \in G$ appears once per column & $\sqrt{t}$ \\
$1$ & $1$ & $J_s = \sum_{i \in G} V_i \otimes F_i$ with permutation matrices $V_i$ (incl.\ $b_s = 0$) & $1$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:transitions} records the four possibilities. The two mixed cases each cost a square root, but on opposite sides of the matrix.
\begin{itemize}
  \item \emph{Case $(f_s, g_s) = (0,0)$.} Each row and each column of $J_s$ has one allowed block $F_i$, possibly zero. Permuting columns makes the matrix block diagonal. Not every label need occur, so $\|J_s\| \le \max_i \|F_i\| \le t$.
  \item \emph{Case $(f_s, g_s) = (1,0)$.} Every label leaves each row since $f_s = 1$, but each column has just one incoming label since $g_s = 0$. Two distinct rows reaching a common column $c$ would require two labels, contrary to $g_s = 0$. Moreover, $b_s \ne 0$ since $g_s = 0$, so distinct $i \in G$ in one row lead to distinct columns. Thus $J_s J_s^*$ is block diagonal with diagonal blocks $\sum_{i \in G} F_i^2$. From $0 \preceq F_i \preceq t I$ and $\sum_i F_i \preceq I$ we obtain $\sum_i F_i^2 \preceq t \sum_i F_i \preceq t I$, hence $\|J_s\| \le \sqrt{t}$.
  \item \emph{Case $(f_s, g_s) = (0,1)$.} We use the column Gram matrix $J_s^* J_s$ instead. Each row admits just one label, so distinct columns have disjoint supports. Every diagonal block of $J_s^* J_s$ equals $\sum_{i \in G} F_i^2 \preceq t I$, giving $\|J_s\| \le \sqrt{t}$.
  \item \emph{Case $(f_s, g_s) = (1,1)$.} We have $U_{s-1} = U_s$ because $b_s$ belongs to both $\spn(b_1,\dots,b_{s-1})$ and $\spn(b_{s+1},\dots,b_k)$. For each $i \in G$ the shift $a \mapsto a + b_s \otimes i$ permutes $U_s \otimes G$. When $b_s = 0$, the permutation is the identity and the $F_i$ simply add on the diagonal. Writing $V_i$ for the permutation matrix on $U_s \otimes G$ gives $J_s = \sum_{i \in G} V_i \otimes F_i$. We can sum these terms without paying for the number of labels. Indeed, the block column $C = \bigl[\, I \otimes F_i^{1/2} \,\bigr]_{i \in G}$ indexed by $i \in G$ satisfies $C^* C = I \otimes \sum_{i \in G} F_i \preceq I$, so $\|C\| \le 1$, and the factorization
  \[
    J_s = C^* \Bigl(\bigoplus_{i \in G} (V_i \otimes I)\Bigr) C
  \]
  gives $\|J_s\| \le \|C^*\| \cdot 1 \cdot \|C\| \le 1$.
\end{itemize}
All four cases give $\|J_s\| \le t^{1 - (f_s + g_s)/2}$. As we read $b_1, \dots, b_k$ from left to right, the rank grows from $0$ to $\operatorname{rank}(H) = k - r$, increasing precisely when $g_s = 0$. Hence $\sum_{s=1}^k g_s = r$. Reading the columns in reverse gives $\sum_{s=1}^k f_s = r$. Submultiplicativity now yields
\[
  \|J_1 J_2 \cdots J_k\| \le \prod_{s=1}^k \|J_s\| \le \prod_{s=1}^k t^{1 - (f_s + g_s)/2} = t^{k - r}. \qedhere
\]
\end{proof}

\subsection{From coset collisions to random linear constraints}
\label{sec:mixture}

The coefficient of a word in the $k$-th moment $\E_A \sum_{a \in G/A} S_a^k$ is a probability, even though the word need not be positive. We represent that probability as the chance that the indices obey a random system of constraints with solution space $W$. The dimension of this space is determined by the intersection of a random $h$-plane with a fixed $d$-plane.

\begin{lemma}[Exact subspace intersection distribution and random-plane moment bound]
\label{lem:mixture}
Fix integers $0 \le d \le n$ and a $d$-dimensional subspace $V_0 \le G = \Ftwo^n$. For every $0 \le j \le \min(d, h)$, the number of $h$-planes $A \le G$ satisfying $\dim(A \cap V_0) = j$ is
\begin{equation}
\label{eq:inter-count}
  N(n, h, d, j) = \gbin{d}{j}\, \gbin{n-d}{h-j}\, 2^{(d-j)(h-j)}.
\end{equation}
Moreover, for every integer $1 \le k \le n + 1$ and every family $\{F_i\}_{i \in G}$ satisfying~\eqref{eq:F-hyp}, with $p_j$ as in~\eqref{eq:pj-Tk},
\begin{equation}
\label{eq:moment-exact-and-union}
  \left\|\E_A \sum_{a \in G/A} S_a^k\right\|
  \le \sum_{j=0}^{\min(k-1, h)} \frac{N(n, h, k-1, j)}{\gbin{n}{h}}\, t^{k-1-j}
  \le \sum_{j=0}^{k-1} \gbin{k-1}{j}\, p_j\, t^{k-1-j}.
\end{equation}
\end{lemma}

\begin{proof}
An $h$-plane $A \le G$ with $\dim(A \cap V_0) = j$ determines two subspaces: the $j$-plane $B = A \cap V_0 \le V_0$, for which there are $\gbin{d}{j}$ choices, and the $(h-j)$-plane $\overline{A} = (A + V_0)/V_0 \le G/V_0$, for which there are $\gbin{n-d}{h-j}$ choices. To count the lifts, fix a complement $V_0'$ to $V_0$ in $G$, so $G/V_0 \cong V_0'$, and a complement $B'$ to $B$ in $V_0$ of dimension $d - j$. With $B$ and $\overline{A}$ fixed, the lifts $A$ of $\overline{A}$ satisfying $A \cap V_0 = B$ correspond bijectively to linear maps $\phi : \overline{A} \to B'$ via $A = B \oplus \{w + \phi(w) : w \in \overline{A}\}$. There are $2^{(d-j)(h-j)}$ such maps, proving~\eqref{eq:inter-count}.

For a fixed $j$-plane, the probability of containment in a uniform $h$-plane $A$ is
\[
  \Pr[B \subseteq A] = \frac{\gbin{n-j}{h-j}}{\gbin{n}{h}} = \prod_{i=0}^{j-1} \frac{2^h - 2^i}{2^n - 2^i} = p_j
\]
for $0 \le j \le h$ (and $0$ for $j > h$), obtained directly by comparing the numbers of ordered independent $j$-tuples in $A$ and in $G$.

Expanding the powers without changing the order of the factors gives
\[
  \E_A \sum_{a \in G/A} S_a^k
  = \sum_{(i_1,\dots,i_k) \in G^k} \Pr_A\bigl[\exists\, a \in G/A : i_1,\dots,i_k \in a\bigr]\, F_{i_1} \cdots F_{i_k}.
\]
A common translation of all indices does not change the collision event. This suggests taking the quotient by the constant column. Let $e = (1, \dots, 1) \in \Ftwo^k$ and $V = \Ftwo^k / \langle e \rangle$, of dimension $k - 1$. For $\mathbf{i} = (i_1,\dots,i_k) \in G^k$, let $S(\mathbf{i}) \le V$ be the span of the $n$ columns of the index matrix modulo $\langle e \rangle$. Subtracting row~$1$ from each of the other rows and equating row and column ranks gives $\dim S(\mathbf{i}) = \dim \spn(i_2 + i_1, \dots, i_k + i_1) \le k - 1$. Now $\mathbf{i}$ lies in one coset of $A$ precisely when $\spn(i_2 + i_1, \dots, i_k + i_1) \subseteq A$, an event of probability $p_{\dim S(\mathbf{i})}$.

We can reproduce these coefficients by a random constraint on the columns. Since $k - 1 \le n$, fix a linear injection $\iota : V \hookrightarrow G$. For a fresh uniform $A'$ drawn from the $h$-planes of $G$, put $U = \iota^{-1}(A') \le V$ and let $W = \pi^{-1}(U) \le \Ftwo^k$ be its preimage under the quotient map $\pi : \Ftwo^k \to V$. Then $\dim W = \dim U + 1$. For each $\mathbf{i} \in G^k$, the constraint $\mathbf{i} \in W \otimes G$ is equivalent to $S(\mathbf{i}) \subseteq U$, or equivalently to $\iota(S(\mathbf{i})) \subseteq A'$. Injectivity of $\iota$ gives $\dim \iota(S(\mathbf{i})) = \dim S(\mathbf{i})$, so
\[
  \Pr_{A'}\bigl[\mathbf{i} \in W \otimes G\bigr] = \Pr_{A'}\bigl[\iota(S(\mathbf{i})) \subseteq A'\bigr] = p_{\dim S(\mathbf{i})}.
\]
Comparing the two probabilities proves the operator identity
\[
  \E_A \sum_{a \in G/A} S_a^k
  = \E_{A'} \left[ \sum_{(i_1,\dots,i_k) \in W(A') \otimes G} F_{i_1} \cdots F_{i_k} \right]
\]
coefficient by coefficient. No sign assumption on the individual words is needed. Only now do we take norms, using the triangle inequality and Lemma~\ref{lem:constraint} with $r = \dim W(A') = \dim U + 1$:
\[
  \left\|\E_A \sum_{a \in G/A} S_a^k\right\|
  \le \E_{A'}\bigl[ t^{k - 1 - \dim U} \bigr]
  = \sum_{j=0}^{\min(k-1, h)} \Pr_{A'}\bigl[\dim(\iota(V) \cap A') = j\bigr]\, t^{k-1-j}.
\]
The count~\eqref{eq:inter-count} for the $(k-1)$-plane $V_0 = \iota(V)$ gives the first bound in~\eqref{eq:moment-exact-and-union}. For the second, fix $0 \le j \le k-1$. If $U$ has dimension $j$, then $U$ contains a $j$-plane. A union bound over the $\gbin{k-1}{j}$ subspaces of $V$ of dimension $j$ bounds the probability by $\gbin{k-1}{j} p_j$. This last step concerns only scalar probabilities.
\end{proof}

\subsection{Guessing a coset after the announcement}
\label{sec:guessing-bound}

The player learns the plane before choosing a measurement. To use~\eqref{eq:moment-exact-and-union} we must therefore account for arbitrary $A$-dependent effects without assuming independence from $A$. We remove the effects inside each trace, after taking a scalar moment.

\begin{lemma}[Hash guessing bound for dominated conditional states]
\label{lem:guessing}
Let $\{R_i\}_{i \in G}$ be positive semidefinite operators on a finite-dimensional Hilbert space $\mathcal{H}$, and suppose there exists $\sigma \succeq 0$ on $\mathcal{H}$ such that
\[
  \sum_{i \in G} R_i \preceq \sigma, \qquad R_i \preceq L^{-1} \sigma \quad (i \in G).
\]
Then for every integer $1 \le k \le n + 1$ and every family of POVMs $\{N^A_a\}_{a \in G/A}$ indexed by $h$-planes $A \le G$,
\begin{equation}
\label{eq:guessing-bound}
  \E_A \sum_{a \in G/A} \Tr\!\left(N^A_a \sum_{i \in a} R_i\right) \le (\Tr\sigma)\, T_k^{1/k},
\end{equation}
where $T_k$ is defined in~\eqref{eq:pj-Tk}. The identical bound holds when $A$ is replaced by $A^\perp$ throughout.
\end{lemma}

\begin{proof}
If $\Tr\sigma = 0$, then $R_i = 0$ for every index and~\eqref{eq:guessing-bound} follows. Suppose $\Tr\sigma > 0$. The domination hypotheses put all the conditional states on the support of $\sigma$. We compress the measurements to this support, where $\sigma$ is invertible. With $F_i := \sigma^{-1/2} R_i \sigma^{-1/2}$ for $i \in G$, the family $\{F_i\}$ satisfies~\eqref{eq:F-hyp} with $t = L^{-1}$.

For each $h$-plane $A$ and coset $a \in G/A$, write $S_a = \sum_{i \in a} F_i$ and $D^A_a = \sigma^{1/2} N^A_a \sigma^{1/2}$. We have $0 \preceq D^A_a \preceq \sigma$, $\sum_{a \in G/A} D^A_a = \sigma$, and the left-hand side of~\eqref{eq:guessing-bound} is $\E_A \sum_{a \in G/A} \Tr(D^A_a S_a)$.

Each pair $(A, a)$ may use its own eigenbasis. Write $S_a = \sum_r \lambda_{A,a,r} \ketbra{\psi_{A,a,r}}{\psi_{A,a,r}}$ with $\lambda_{A,a,r} \ge 0$, and assign the scalar weights
\[
  w_{A,a,r} := \gbin{n}{h}^{-1} \bra{\psi_{A,a,r}} D^A_a \ket{\psi_{A,a,r}} \ge 0.
\]
Their total mass is
\[
  \sum_A \sum_{a \in G/A} \sum_r w_{A,a,r}
  = \E_A \sum_{a \in G/A} \Tr(D^A_a)
  = \Tr\sigma.
\]
The scalar power-mean inequality applied to the $\lambda_{A,a,r}$ with weights $w_{A,a,r}$ gives
\begin{align*}
  \E_A \sum_{a \in G/A} \Tr(D^A_a S_a)
  = \sum_{A,a,r} w_{A,a,r} \lambda_{A,a,r}
  &\le (\Tr\sigma)^{1 - 1/k} \left( \sum_{A,a,r} w_{A,a,r} \lambda_{A,a,r}^k \right)^{1/k} \\
  &= (\Tr\sigma)^{1 - 1/k} \left( \E_A \sum_{a \in G/A} \Tr(D^A_a S_a^k) \right)^{1/k}.
\end{align*}
Since $S_a^k \succeq 0$ and $D^A_a \preceq \sigma$, positivity of the trace pairing gives $\Tr(D^A_a S_a^k) \le \Tr(\sigma S_a^k)$. This removes the $A$-dependent measurement $\{N^A_a\}$ term by term, without requiring simultaneous diagonalization. Lemma~\ref{lem:mixture} with $t = L^{-1}$ now yields
\[
  \E_A \sum_{a \in G/A} \Tr(D^A_a S_a^k)
  \le \Tr\!\left(\sigma\,\E_A \sum_{a \in G/A} S_a^k\right)
  \le (\Tr\sigma)\left\|\E_A \sum_{a \in G/A} S_a^k\right\|
  \le (\Tr\sigma)\, T_k.
\]
Substitution into the power-mean bound gives~\eqref{eq:guessing-bound}. Orthogonal complementation $A \mapsto A^\perp$ permutes the $h$-planes of $G$. Thus $A^\perp$ is uniform, and the same estimate applies to measurements indexed by $A^\perp$.
\end{proof}

\section{Threshold Vector Splitting and Proof of Theorem~\ref{thm:main}}
\label{sec:splitting}

For a general unit vector $u \in \mathcal{H}_R \otimes \mathcal{H}_B \otimes \mathcal{H}_C$, the obstacle to applying Lemma~\ref{lem:guessing} to Bob's states $R_i$ is the trace cost of $L^{-1}$ domination. The inequality $R_i \preceq L^{-1} \sigma$ is useful only if the majorant has small trace. For instance, measuring $\ket{A_{x,z}}$ in the computational basis and giving the outcome $i$ to Bob puts the $R_i$ on orthogonal flags. Summing over those flags forces $\Tr\sigma \ge L$. Yet the measurement erases the phase, and Charlie's Fourier states satisfy $L^{-1}$ domination with a trace-one majorant.

A general $u$ need not behave like this example in either basis. We will split it as $u = u_0 + u_1$. The part $u_1$ carrying the excess over a computational threshold has controlled Fourier marginals; the remainder $u_0$ stays below the threshold. Thus we can use $u_0$ for Bob's test and $u_1$ for Charlie's.

We express $u \in \Cfield^D \otimes \mathcal{H}_B \otimes \mathcal{H}_C$ in the referee's computational basis as
\[
  u = \sum_{i \in G} \ket{i}_R \otimes \vvec(T_i),
\]
where $T_i : \overline{\mathcal{H}_C} \to \mathcal{H}_B$ and $\sum_{i \in G} \|T_i\|_{\HS}^2 = \|u\|^2 = 1$. With this vectorization convention the unnormalized states for outcome $i$ are $R_i := T_i T_i^*$ on Bob's side and $(T_i^* T_i)^{\T}$ on Charlie's. Their traces include the probability of the outcome.

\subsection{A common threshold and its positive spectral projections}
\label{sec:threshold-opt}

A low threshold costs little in trace but can leave many directions above it. We charge for both the threshold and the excess, reusing the channel symbol for this objective now that the channel is absorbed into the state. For a Hermitian operator $H$, its positive part $H_+$ retains the strictly positive eigenvalues and sets all others to zero.

\begin{lemma}[Threshold minimization and spectral-projection sum bound]
\label{lem:threshold}
Given positive semidefinite operators $\{R_i\}_{i \in G}$ on $\mathcal{H}_B$ with $\sum_{i \in G} \Tr R_i = 1$, consider the convex optimization problem
\begin{equation}
\label{eq:threshold-obj}
  \min_{S \succeq 0}\; \Phi(S), \qquad \Phi(S) := L \Tr S + \sum_{i \in G} \Tr(R_i - S)_+.
\end{equation}
A minimizer $S \succeq 0$ exists and satisfies $\Phi(S) \le 1$. Moreover, letting $P_i$ denote the orthogonal projection onto the strictly positive eigenspace of $R_i - S$, every minimizer $S$ obeys
\begin{equation}
\label{eq:proj-sum}
  \sum_{i \in G} P_i \preceq L I_B.
\end{equation}
\end{lemma}

\begin{proof}
The objective $\Phi$ is continuous on the closed cone $\{S \succeq 0\}$, and $\Phi(0) = \sum_{i \in G} \Tr R_i = 1$. On the sublevel set $\{S \succeq 0 : \Phi(S) \le 1\}$ we have $0 \le L \Tr S \le 1$. This set is therefore bounded and, in finite dimensions, compact. It follows that $\Phi$ attains its minimum at some $S \succeq 0$ with $\Phi(S) \le 1$.

Zero eigenvalues of $R_i - S$ preclude a two-sided differentiation argument in general. We need only perturbations that raise the threshold. Fix a unit vector $v \in \mathcal{H}_B$ and let $H = \ketbra{v}{v} \succeq 0$. For $\epsilon > 0$, the point $S + \epsilon H$ is feasible. Minimality of $S$ makes the right derivative of $\Phi$ at $S$ along $H$ nonnegative:
\begin{equation}
\label{eq:dir-deriv}
  0 \le \lim_{\epsilon \downarrow 0} \frac{\Phi(S + \epsilon H) - \Phi(S)}{\epsilon}
  = L \Tr H + \sum_{i \in G} \lim_{\epsilon \downarrow 0} \frac{\Tr(R_i - S - \epsilon H)_+ - \Tr(R_i - S)_+}{\epsilon}.
\end{equation}
To compute the derivative we use $\Tr(X_+) = \max_{0 \preceq Q \preceq I} \Tr(Q X)$. Put $X_i = R_i - S$ and $f_i(\epsilon) := \Tr(X_i - \epsilon H)_+ = \max_{0 \preceq Q \preceq I} \bigl(\Tr(Q X_i) - \epsilon \Tr(Q H)\bigr)$. The set $\mathcal{Q}_i$ of maximizers at $\epsilon = 0$ consists of the effects $Q = P_i + Q_0$ with $0 \preceq Q_0 \preceq \Pi_{\ker X_i}$. Indeed, a maximizing effect acts as the identity on the positive spectral subspace of $X_i$ and vanishes on the negative one. Only its action on the kernel is free.

On the one hand, inserting $Q = P_i \in \mathcal{Q}_i$ (choosing $Q_0 = 0$ on $\ker X_i$) gives $f_i(\epsilon) \ge \Tr(P_i X_i) - \epsilon \Tr(P_i H) = f_i(0) - \epsilon \bra{v} P_i \ket{v}$ for all $\epsilon > 0$, whence
\[
  \liminf_{\epsilon \downarrow 0} \frac{f_i(\epsilon) - f_i(0)}{\epsilon} \ge -\bra{v} P_i \ket{v}.
\]
For the upper bound, let $\epsilon_m \downarrow 0$ realize the limsup of the difference quotients, and let $Q_m$ attain $f_i(\epsilon_m)$. Then
\[
  \frac{f_i(\epsilon_m) - f_i(0)}{\epsilon_m}
  = \frac{\Tr(Q_m X_i) - f_i(0)}{\epsilon_m} - \Tr(Q_m H)
  \le -\Tr(Q_m H),
\]
since $\Tr(Q_m X_i) \le f_i(0)$. Compactness of $\{0 \preceq Q \preceq I\}$ gives a convergent subsequence $Q_{m_r} \to Q_*$. Continuity of $f_i$ implies $\Tr(Q_* X_i) = f_i(0)$, so $Q_* \in \mathcal{Q}_i$. In particular, $Q_* = P_i + Q_0$ with $Q_0 \succeq 0$. As $H = \ketbra{v}{v} \succeq 0$, we have $\Tr(Q_* H) = \bra{v} P_i \ket{v} + \bra{v} Q_0 \ket{v} \ge \bra{v} P_i \ket{v}$. Along the chosen subsequence this gives
\[
  \limsup_{\epsilon \downarrow 0} \frac{f_i(\epsilon) - f_i(0)}{\epsilon} \le -\bra{v} P_i \ket{v}.
\]
Hence the right-hand derivative exists and equals $-\bra{v} P_i \ket{v}$ even when $R_i - S$ is singular. Substitution into~\eqref{eq:dir-deriv} and homogeneity give $0 \le L \braket{v}{v} - \bra{v}\bigl(\sum_{i \in G} P_i\bigr)\ket{v}$ for all $v \in \mathcal{H}_B$, proving~\eqref{eq:proj-sum}.
\end{proof}

\subsection{From a common threshold to two marginal bounds}
\label{sec:factorization}

The threshold controls the marginals, but the two tests act on the same vector. A factorization of each coefficient matrix lets us split the vector itself. The projection bound will then control the sum of the excess terms in every Fourier direction.

\begin{lemma}[Vector splitting with dual marginal dominations]
\label{lem:split}
Let $u = \sum_{i \in G} \ket{i}_R \otimes \vvec(T_i)$ be a unit vector with $R_i = T_i T_i^*$, and let $S \succeq 0$ minimize~\eqref{eq:threshold-obj}. Then there exists a decomposition $T_i = U_i + V_i$ ($i \in G$), defining subnormalized vectors $u_0 = \sum_{i \in G} \ket{i}_R \otimes \vvec(U_i)$ and $u_1 = \sum_{i \in G} \ket{i}_R \otimes \vvec(V_i)$ with $u = u_0 + u_1$, together with positive semidefinite operators $\sigma_B$ on $\mathcal{H}_B$ and $\sigma_C$ on $\mathcal{H}_C$, such that:
\begin{enumerate}
  \item \emph{Computational side (Bob).} For every $i \in G$,
  \[
    U_i U_i^* \preceq L^{-1} \sigma_B, \qquad
    \sum_{i \in G} U_i U_i^* \preceq \sigma_B, \qquad
    \Tr \sigma_B \le 5.
  \]
  \item \emph{Fourier side (Charlie).} Letting $W_j := D^{-1/2} \sum_{i \in G} (-1)^{i \cdot j} V_i$ be the Fourier-basis component matrices of $u_1$ (so $u_1 = \sum_{j \in G} \ket{\widehat{j}}_R \otimes \vvec(W_j)$), for every $j \in G$,
  \[
    (W_j^* W_j)^{\T} \preceq L^{-1} \sigma_C, \qquad
    \sum_{j \in G} (W_j^* W_j)^{\T} = \sigma_C, \qquad
    \Tr \sigma_C \le 1.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $E_i := (R_i - S)_+ \succeq 0$ for $i \in G$. The inequality $R_i - S \preceq (R_i - S)_+ = E_i$ gives $T_i T_i^* = R_i \preceq S + E_i$. The block row $D_i := [\,S^{1/2}\ \ E_i^{1/2}\,]$ therefore satisfies $D_i D_i^* = S + E_i \succeq T_i T_i^*$. In particular, $\operatorname{im}(T_i) \subseteq \operatorname{im}(D_i D_i^*)$. With the Moore--Penrose inverse denoted by a superscript $+$, the operator
\[
  K_i := D_i^* (D_i D_i^*)^+ T_i
\]
satisfies
\[
  D_i K_i = (D_i D_i^*)(D_i D_i^*)^+ T_i = T_i
\]
and
\[
  K_i^* K_i = T_i^* (D_i D_i^*)^+ D_i D_i^* (D_i D_i^*)^+ T_i = T_i^* (D_i D_i^*)^+ T_i \preceq I,
\]
because $T_i T_i^* \preceq D_i D_i^*$ implies $\|((D_i D_i^*)^+)^{1/2} T_i\| \le 1$ by conjugating the order inequality with the inverse square root on the support. This argument includes singular $S + E_i$. Equivalently, $K_i K_i^* \preceq I$. Write $K_i = \begin{bmatrix} K_{i,0} \\ K_{i,1} \end{bmatrix}$ in the rows corresponding to $S^{1/2}$ and $E_i^{1/2}$, and let $U_i := S^{1/2} K_{i,0}$ and $V_i := E_i^{1/2} K_{i,1}$. Since $K_{i,0} K_{i,0}^* \preceq I$ and $K_{i,1} K_{i,1}^* \preceq I$, we have
\begin{equation}
\label{eq:factor-bounds}
  T_i = U_i + V_i, \qquad U_i U_i^* \preceq S, \qquad V_i V_i^* \preceq E_i \qquad (i \in G).
\end{equation}

The excess part has squared norm
\[
  \|u_1\|^2 = \sum_{i \in G} \Tr(V_i V_i^*) \le \sum_{i \in G} \Tr E_i \le \Phi(S) \le 1,
\]
so the triangle inequality gives $\|u_0\| \le \|u\| + \|u_1\| \le 2$. This suffices for the trace bound below, but subnormalization requires a little more. Write $H_i = S + E_i = R_i + (S - R_i)_+$. The construction gives $V_i = E_i H_i^+ T_i$. Since $E_i H_i^+ H_i = E_i$ by support inclusion and $(S - R_i)_+ E_i = 0$, cyclicity of the trace gives
\[
  \Tr(V_i T_i^*) = \Tr(E_i H_i^+ R_i)
  = \Tr E_i - \Tr\!\bigl((S - R_i)_+ E_i H_i^+\bigr) = \Tr E_i.
\]
In particular, $\Re\Tr(V_i U_i^*) = \Tr E_i - \Tr(V_i V_i^*) \ge 0$ by~\eqref{eq:factor-bounds}. Summing the squared norms of $T_i = U_i + V_i$ now yields $\|u_0\|^2 + \|u_1\|^2 \le \|u\|^2 = 1$. Neither vector has been renormalized.

On the computational side, define
\[
  \sigma_B := L S + \sum_{i \in G} U_i U_i^* \succeq 0.
\]
By construction $\sum_{i \in G} U_i U_i^* \preceq \sigma_B$ and $U_i U_i^* \preceq S \preceq L^{-1} \sigma_B$ for every $i \in G$. Even the coarser triangle estimate gives
\[
  \Tr \sigma_B = L \Tr S + \|u_0\|^2 \le \Phi(S) + 4 \le 5.
\]

The Fourier estimate uses the supports of the excess terms rather than their sizes. Let $P_i$ be the strictly positive spectral projection of $R_i - S$. Since $V_i V_i^* \preceq E_i = P_i (R_i - S) P_i$, the range of $V_i$ lies in that of $P_i$. Thus $P_i V_i = V_i$ for $i \in G$.

For the block row $P_{\mathrm{row}} = [\,P_i\,]_{i \in G}$ of the $P_i$, Lemma~\ref{lem:threshold} gives $P_{\mathrm{row}} P_{\mathrm{row}}^* = \sum_{i \in G} P_i \preceq L I_B$, hence $\|P_{\mathrm{row}}\|^2 \le L$. The signs in a Fourier sum do not change the norm of the input to this row. For every $j \in G$ and $q \in \overline{\mathcal{H}_C}$,
\[
  \left\|\sum_{i \in G} (-1)^{i \cdot j} V_i q\right\|^2
  = \left\|P_{\mathrm{row}} \bigl((-1)^{i \cdot j} V_i q\bigr)_{i \in G}\right\|^2
  \le L \sum_{i \in G} \|V_i q\|^2
  = L\, \bra{q} \Bigl(\sum_{i \in G} V_i^* V_i\Bigr) \ket{q}.
\]
Dividing by $D = L^2$ yields the operator inequality
\[
  W_j^* W_j \preceq \frac{L}{D} \sum_{i \in G} V_i^* V_i = L^{-1} \sum_{i \in G} V_i^* V_i \qquad (j \in G).
\]
Orthogonality of the characters $(-1)^{i \cdot j}$ gives Parseval's identity $\sum_{j \in G} W_j^* W_j = \sum_{i \in G} V_i^* V_i$. Transposition preserves positive semidefinite order and trace. Thus with $\sigma_C := \bigl(\sum_{i \in G} V_i^* V_i\bigr)^{\T}$ we obtain $(W_j^* W_j)^{\T} \preceq L^{-1} \sigma_C$, $\sum_{j \in G} (W_j^* W_j)^{\T} = \sigma_C$, and $\Tr \sigma_C = \|u_1\|^2 \le 1$.
\end{proof}

\begin{remark}[Refining the constant prefactor]
\label{rem:const-9}
Even without the subnormalization argument, the two trace costs can be estimated together. Writing $a := \sum_{i \in G} \Tr E_i \in [0, 1]$ gives $L \Tr S \le 1 - a$ and $\|u_0\| \le 1 + \sqrt{a}$, hence $\Tr \sigma_B \le 1 - a + (1 + \sqrt{a})^2 = 2 + 2\sqrt{a} \le 4$. This alone improves the prefactor $(\sqrt{5}+1)^2 \approx 10.472$ in Theorem~\ref{thm:main} to $9$. We retain $(\sqrt{5}+1)^2$ in~\eqref{eq:main-bound} to make explicit what follows from the triangle estimate $\|u_0\| \le 2$.
\end{remark}

\subsection{Completing the proof of Theorem~\ref{thm:main}}
\label{sec:complete-proof}

The two estimates concern different pieces of the same vector. These pieces need not be orthogonal, so we add their contributions before squaring.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:full}, proved independently in Section~\ref{sec:full}, gives $2/(L+1) \le p_{\comp}$. For the upper bound, fix a unit vector $u \in \mathcal{H}_R \otimes \mathcal{H}_B \otimes \mathcal{H}_C$ and the joint effect $M$ of Section~\ref{sec:reduction}. Lemma~\ref{lem:split} gives $u = u_0 + u_1$ independently of the announced plane.

The triangle inequality for the seminorm induced by $M \succeq 0$ and the two bounds in~\eqref{eq:marginal-dom} give
\[
  \bra{u} M \ket{u}^{1/2}
  = \|M^{1/2} u\|
  \le \|M^{1/2} u_0\| + \|M^{1/2} u_1\|
  \le \bra{u_0} M_B \ket{u_0}^{1/2} + \bra{u_1} M_C \ket{u_1}^{1/2}.
\]
In the computational basis, $\bra{u_0} M_B \ket{u_0}$ depends only on the referee's register $R$ and Bob's share. Tracing out $C$ gives
\[
  \bra{u_0} M_B \ket{u_0}
  = \E_A \sum_{x \in G/A} \Tr\!\left(B^A_x \sum_{i \in x+A} U_i U_i^*\right)
  \le (\Tr \sigma_B)\, T_k^{1/k}
  \le 5\, T_k^{1/k},
\]
by Lemmas~\ref{lem:split}(1) and~\ref{lem:guessing}. For $\bra{u_1} M_C \ket{u_1}$ we instead use the Fourier basis on $R$ and trace out $B$. This gives
\[
  \bra{u_1} M_C \ket{u_1}
  = \E_A \sum_{z \in G/A^\perp} \Tr\!\left(C^A_z \sum_{j \in z+A^\perp} (W_j^* W_j)^{\T}\right)
  \le (\Tr \sigma_C)\, T_k^{1/k}
  \le T_k^{1/k},
\]
by Lemmas~\ref{lem:split}(2) and~\ref{lem:guessing}, now with the uniform $h$-plane $A^\perp$. The two contributions give $\|M^{1/2} u\| \le (\sqrt{5} + 1) T_k^{1/(2k)}$. Squaring and using $p_{\comp} \le 1$ proves~\eqref{eq:main-bound}.

To see how the moment order affects the exponent in~\eqref{eq:explicit-exp}, first separate the cost of containment from that of counting subspaces. For $0 \le j \le h$, each factor in~\eqref{eq:pj-Tk} satisfies $(L - 2^i)/(L^2 - 2^i) \le L^{-1}$, so $p_j \le L^{-j}$. This remains true for $j > h$ since $p_j = 0$. For $0 \le j \le s$, factoring the leading powers of two out of the Gaussian binomial gives
\[
  \gbin{s}{j} = 2^{j(s-j)} \prod_{i=0}^{j-1} \frac{1 - 2^{-(s-i)}}{1 - 2^{-(j-i)}}
  \le \frac{2^{j(s-j)}}{\prod_{r=1}^{j} (1 - 2^{-r})}.
\]
The denominator satisfies $\prod_{r=1}^j (1 - 2^{-r}) \ge \frac{1}{2} \bigl(1 - \sum_{r=2}^j 2^{-r}\bigr) \ge \frac{1}{4}$ for every $j \ge 0$, whence $\gbin{s}{j} \le 4 \cdot 2^{j(s-j)} \le 4 \cdot 2^{s^2/4}$. Substituting both bounds into $T_{s+1}$ gives
\[
  T_{s+1}
  = \sum_{j=0}^{s} \gbin{s}{j}\, p_j\, L^{-(s-j)}
  \le \sum_{j=0}^{s} 4 \cdot 2^{s^2/4} L^{-s}
  = 4(s + 1)\, 2^{s^2/4}\, L^{-s}.
\]
The cost of counting subspaces grows quadratically in the order on the logarithmic scale. Balancing it against the loss from taking the root suggests $s = \lfloor 2\sqrt{h} \rfloor$ and $k = s + 1$. For $h \ge 1$ we have $2 \le s \le 2h = n$, so $3 \le k \le n + 1$ is admissible. The rounding costs little: $s + 1 > 2\sqrt{h}$ implies $4h < (s+1)^2$, whence
\[
  \frac{h + s^2/4}{s + 1}
  < \frac{(s+1)^2/4 + s^2/4}{s + 1}
  = \frac{2s^2 + 2s + 1}{4(s+1)}
  = \frac{s}{2} + \frac{1}{4(s+1)}
  \le \sqrt{h} + \frac{1}{12}.
\]
The remaining overhead is constant. The function $k \mapsto \frac{\log_2(4k)}{k}$ decreases for $k \ge 3$, and at the left endpoint $\frac{\log_2 12}{3} < \frac{5}{4}$ because $12^4 = 20736 < 32768 = 2^{15}$. Also, $(\sqrt{5}+1)^2 = 6 + 2\sqrt{5} < 11 < 2^{7/2}$ since $20 < 25$ and $121 < 128$. Taking base-two logarithms in~\eqref{eq:main-bound} gives
\begin{align*}
  \log_2 p_{\comp}
  &\le \log_2\bigl((\sqrt{5}+1)^2\bigr) + \frac{\log_2(4k)}{k} + \frac{s^2/4 - hs}{k} \\
  &= -h + \frac{h + s^2/4}{s + 1} + \frac{\log_2(4k)}{k} + \log_2\bigl((\sqrt{5}+1)^2\bigr) \\
  &< -h + \sqrt{h} + \frac{1}{12} + \frac{5}{4} + \frac{7}{2}
  < -h + \sqrt{h} + 5.
\end{align*}
This proves~\eqref{eq:explicit-exp}. After taking negative base-two logarithms and dividing by the number of qubits, we obtain the limit $1/2$ along the even integers from the two bounds.
\end{proof}

Table~\ref{tab:tk} compares the values of $T_k$, the uncapped logarithmic bound $\log_2\bigl((\sqrt{5}+1)^2 T_k^{1/k}\bigr)$, and the envelope $-h + \sqrt{h} + 5$. For small $h$ the bound on the probability exceeds $1$, so the cap at $1$ matters. By $n = 24$ ($h = 12$) the bound is below $1$. The leading term in the logarithm is $-n/2$.

\begin{table}[t]
\centering
\small
\caption{Values of $T_k$ at $k = \lfloor 2\sqrt{h}\rfloor + 1$. The last two columns give the uncapped $\log_2$ bound in~\eqref{eq:main-bound} and the envelope $-h + \sqrt{h} + 5$ in~\eqref{eq:explicit-exp}.}
\label{tab:tk}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$h$ & $n = 2h$ & $k$ & Exact $T_k$ or $\log_2 T_k$ & $\log_2\bigl((\sqrt{5}+1)^2 T_k^{1/k}\bigr)$ & $-h + \sqrt{h} + 5$ \\
\midrule
$1$   & $2$   & $3$  & $3/4$ ($\log_2 \approx -0.4150$)                    & $3.2501$    & $5.0000$ \\
$2$   & $4$   & $3$  & $27/112$ ($\log_2 \approx -2.0525$)                 & $2.7043$    & $4.4142$ \\
$3$   & $6$   & $4$  & $1923/79360$ ($\log_2 \approx -5.3670$)             & $2.0467$    & $3.7321$ \\
$4$   & $8$   & $5$  & $10838563/13158776832$ ($\log_2 \approx -10.2456$)  & $1.3394$    & $3.0000$ \\
$12$  & $24$  & $7$  & $\log_2 T_7 \approx -60.5389$                       & $-5.2599$   & $-3.5359$ \\
$32$  & $64$  & $12$ & $\log_2 T_{12} \approx -318.9434$                   & $-23.1901$  & $-21.3431$ \\
$64$  & $128$ & $17$ & $\log_2 T_{17} \approx -957.1313$                   & $-52.9134$  & $-51.0000$ \\
$100$ & $200$ & $21$ & $\log_2 T_{21} \approx -1897.1213$                  & $-86.9506$  & $-85.0000$ \\
$256$ & $512$ & $33$ & $\log_2 T_{33} \approx -7933.1180$                  & $-237.0090$ & $-235.0000$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Exact Value of Simultaneous Full Search}
\label{sec:full}

In full search each player must report $(x,z)$. Keeping only one report now leaves a rank-one projector on the referee's register. This difference makes a pairwise estimate sharp: the optimum is $p_{\full} = 2/(L+1)$ for every even $n \ge 2$.

\begin{proof}[Proof of Proposition~\ref{prop:full}]
We have $p_{\full} \le p_{\comp}$: whenever both players return $(x,z)$ correctly, they also win complementary search if Bob discards $z$ and Charlie discards $x$.

\paragraph{Upper bound ($p_{\full} \le 2/(L+1)$).}
We work in finite dimensions by the compression argument of Section~\ref{sec:reduction}. The local $A$-dependent POVMs $\{B^A_{x,z}\}$ on $\mathcal{H}_B$ and $\{C^A_{x,z}\}$ on $\mathcal{H}_C$ admit projective dilations with fixed input embeddings. For each $A$, identify the answer labels with a basis of the same ancilla. Extend the isometry $v \mapsto \sum_{x,z} (B^A_{x,z})^{1/2} v \otimes \ket{x,z}$ from the subspace with a fixed initial ancilla to a unitary, and pull the ancilla projections back by this unitary. The same construction on Charlie's side uses a separate ancilla. The embedded input is independent of the question, and the winning effect for $A$ is the projection
\[
  P_A = \sum_{x \in G/A,\, z \in G/A^\perp} \ketbra{A_{x,z}}{A_{x,z}} \otimes \widetilde{B}^A_{x,z} \otimes \widetilde{C}^A_{x,z}.
\]
For two $h$-planes $A$ and $A'$, enlarge $P_A$ to $Q_A = \sum_{x,z} \ketbra{A_{x,z}}{A_{x,z}} \otimes \widetilde{B}^A_{x,z} \otimes I_C$ by retaining only Bob's answer. Enlarge $P_{A'}$ to $R_{A'} = \sum_{x',z'} \ketbra{A'_{x',z'}}{A'_{x',z'}} \otimes I_B \otimes \widetilde{C}^{A'}_{x',z'}$ by retaining only Charlie's. The inclusions $P_A \preceq Q_A$ and $P_{A'} \preceq R_{A'}$ let us insert the two larger projections, in that order, between the original projections without changing their product. On the mutually orthogonal answer blocks $\widetilde{B}^A_{x,z} \otimes \widetilde{C}^{A'}_{x',z'}$, the middle product reduces to a product of two rank-one referee projections. Consequently,
\[
  \|P_A P_{A'}\|
  \le \|Q_A R_{A'}\|
  \le \max_{\substack{x,z \\ x',z'}} \bigl|\braket{A_{x,z}}{A'_{x',z'}}\bigr|
  = \frac{|A \cap A'|}{L}.
\]
For any representatives $x, x', z, z'$ we have
\[
  \braket{A_{x,z}}{A'_{x',z'}}
  = \frac{1}{L} \sum_{\substack{v \in A,\, w \in A' \\ v + x = w + x'}} (-1)^{v \cdot z + w \cdot z'},
\]
where the sum ranges over $(x + A) \cap (x' + A')$. This affine intersection has size either $0$ or $|A \cap A'|$. At $x = x' = z = z' = 0$ all the signs agree and the larger size is attained.

To average the overlaps, let $m = \gbin{n}{h}$ be the number of $h$-planes, and form the block row $K = m^{-1/2} [\,P_A\,]_A$. The operators $\E_A P_A = K K^*$ and the $m \times m$ block Gram matrix $K^* K = \bigl(m^{-1} P_A P_{A'}\bigr)_{A, A'}$ have equal norm. For a block vector $\psi = (\psi_A)_A$, put $y_A = \|\psi_A\|$. Then
\[
  |\bra{\psi} K^* K \ket{\psi}|
  \le \frac{1}{m} \sum_{A, A'} \|P_A P_{A'}\|\, y_A y_{A'}
  \le \left(\max_A \E_{A'} \|P_A P_{A'}\|\right) \|y\|^2,
\]
by Schur's test, since $\|P_A P_{A'}\|$ is symmetric in the two questions. Invariance under $\mathrm{GL}(n, \Ftwo)$ makes $\E_{A'} |A \cap A'|$ independent of $A$. The zero vector always contributes, and each nonzero vector of $A$ lies in a uniform $h$-plane $A'$ with the same probability. Thus
\[
  \E_{A'} |A \cap A'|
  = 1 + (L - 1) \frac{L - 1}{D - 1}
  = 1 + \frac{L - 1}{L + 1}
  = \frac{2L}{L + 1}.
\]
Dividing by $L$ gives $\|\E_A P_A\| \le 2/(L+1)$ for the fixed measurement family. This norm bounds the success probability of every input state for that family. Taking the supremum over strategies gives $p_{\full} \le 2/(L+1)$.

There is also a shorter route through a spread. The identification $\Ftwo^{2h} \cong \mathbb{F}_{2^h}^2$ gives $L + 1$ distinct $h$-planes meeting pairwise only at zero, with squared basis overlap $c = 1/L^2$. On the spread, Tomamichel, Fehr, Kaniewski, and Wehner~\cite[Theorem~4]{TFKW13} give $\frac{1}{L+1} + \frac{L}{L+1}\sqrt{c} = \frac{2}{L+1}$. Averaging the spread over $\mathrm{GL}(n, \Ftwo)$ makes each of its $h$-planes uniform.

\paragraph{Exact matching lower bound ($p_{\full} \ge 2/(L+1)$).}
The upper bound suggests treating the computational and Fourier labels symmetrically. We use the seed
\[
  \ket{\eta} := \frac{\ket{0} + \ket{\widehat{0}}}{\sqrt{2 + 2/L}} \in \Cfield^D,
\]
which is normalized since $\braket{0}{\widehat{0}} = D^{-1/2} = L^{-1}$. For $(a, b) \in G^2$, let $X^a = \sum_{i \in G} \ketbra{i+a}{i}$ and $Z^b = \sum_{i \in G} (-1)^{b \cdot i} \ketbra{i}{i}$ denote the real Pauli operators, and define the Pauli-covariant measurement
\[
  N_{a,b} := \frac{1}{D} X^a Z^b \ketbra{\eta}{\eta} Z^b X^a \succeq 0 \qquad ((a,b) \in G^2).
\]
The Pauli twirl $\frac{1}{D} \sum_{a,b \in G} X^a Z^b M Z^b X^a = (\Tr M) I_D$ with $M = \ketbra{\eta}{\eta}$ gives $\sum_{a,b \in G} N_{a,b} = I_D$. Thus $\{N_{a,b}\}_{a,b \in G}$ is a POVM.

The channel measures $\ket{A_{x,z}}$ with $\{N_{a,b}\}$ and sends the classical outcome $(a, b) \in G^2$ to both players. From $(a, b)$ and the now public $A$, each returns $(a + A,\, b + A^\perp)$. They win precisely when $a \in x + A$ and $b \in z + A^\perp$.

All winning outcomes have the same probability. Indeed, $\ket{A_{x,z}} = X^x Z^z \ket{A_{0,0}}$, and the conditions $a \in x + A$ and $b \in z + A^\perp$ imply $a + x \in A$ and $b + z \in A^\perp$. The corresponding translation and modulation stabilize the unshifted state, so
\[
  Z^b X^a \ket{A_{x,z}} = \pm X^{a+x} Z^{b+z} \ket{A_{0,0}} = \pm \ket{A_{0,0}}.
\]
Direct evaluation gives $\braket{0}{A_{0,0}} = L^{-1/2}$ and $\braket{\widehat{0}}{A_{0,0}} = D^{-1/2} L^{-1/2} |A| = L^{-1/2}$, whence
\[
  \bigl|\braket{\eta}{A_{0,0}}\bigr|^2 = \frac{(2 L^{-1/2})^2}{2 + 2/L} = \frac{4/L}{2(L+1)/L} = \frac{2}{L + 1}.
\]
There are $|A| \cdot |A^\perp| = L \cdot L = D$ winning outcomes $(a, b) \in (x + A) \times (z + A^\perp)$. For every $h$-plane $A$ and every pair $(x,z)$ their probabilities sum to
\[
  \sum_{a \in x+A,\, b \in z+A^\perp} \bra{A_{x,z}} N_{a,b} \ket{A_{x,z}}
  = D \cdot \frac{1}{D} \bigl|\braket{\eta}{A_{0,0}}\bigr|^2
  = \frac{2}{L + 1}.
\]
This matches the upper bound and proves $p_{\full} = 2/(L+1)$.
\end{proof}

\begin{remark}[Relation to unentangled benchmarks and classical observations]
\label{rem:full-benchmarks}
The exact value $2/(L+1)$ matches the balanced ($k = n/2$) specialization of the unentangled extended-game winning probability derived by Schleppy and Soljanin~\cite[Theorem~2]{SS25}; Proposition~\ref{prop:full} confirms that pre-shared entanglement yields no improvement for balanced full search. For comparison, a naive computational-basis measurement of all $n$ qubits identifies a point of $x + A$ with certainty while leaving $z \in G/A^\perp$ uniform, giving winning probability $1/L$ in both games. If instead a channel measures only a fixed $h$-coordinate subset in the computational basis and discards the remaining $h$ qubits, let $K \le G$ be the $h$-dimensional kernel of that coordinate restriction: conditioned on $A$ and the outcome, the unobserved computational string is uniform on an affine translate of $K$ (since the average input state is $I/D$), so its coset modulo $A$ is uniform among $L / |K \cap A|$ possibilities independently of $z$. The optimal joint success from that partial classical record is therefore $|K \cap A| / L^2$, which averages over $A$ to $2 / (L(L+1))$.
\end{remark}

\section{Structural Obstructions: Pairwise Overlaps and the Two-Copy Frame}
\label{sec:obstructions}

In full search one player's answer specifies an entire basis vector. In complementary search it specifies a subspace, and the larger overlap of two such subspaces accounts for the exponent loss in the pairwise estimate. Proposition~\ref{prop:obstructions} also identifies a different obstruction to the $1/2$-per-qubit rate of Theorem~\ref{thm:main}: the two-copy frame has a common fixed vector for every question.

\subsection{Exact cross-coset overlaps and the \texorpdfstring{$1/4$}{1/4}-per-qubit ceiling}
\label{sec:pairwise}

Shifting the labels changes only row and column phases in the overlap matrix. Its singular values can therefore be read from the intersections of the underlying linear spaces.

\begin{proof}[Proof of Proposition~\ref{prop:obstructions}(1)]
Fix $h$-planes $A, A' \le G$ with $j = \dim(A \cap A')$ and classes $x \in G/A$, $z \in G/(A')^\perp$. The translation $X^x$ moves the computational coset while preserving each Fourier line. Conversely, the modulation $Z^z$ moves the Fourier coset while preserving each computational line. Unitary conjugation therefore makes $\bigl\|\Pi^{\comp}_{x+A} \Pi^{\Four}_{z+(A')^\perp}\bigr\|$ independent of $(x, z)$, and it suffices to take $x = 0$ and $z = 0$.

With respect to $\{\ket{i} : i \in A\}$ and $\{\ket{\widehat{b}} : b \in (A')^\perp\}$, the overlap matrix $B : \Cfield^{(A')^\perp} \to \Cfield^A$ has entries
\[
  B_{i,b} = \braket{i}{\widehat{b}} = D^{-1/2} (-1)^{i \cdot b} = \frac{1}{L} (-1)^{i \cdot b} \qquad (i \in A,\; b \in (A')^\perp).
\]
Its row Gram matrix $G_{\mathrm{row}} = B B^*$ has entries indexed by $i, i' \in A$:
\[
  (G_{\mathrm{row}})_{i, i'}
  = \frac{1}{L^2} \sum_{b \in (A')^\perp} (-1)^{(i + i') \cdot b}
  = \begin{cases}
      1/L, & \text{if } i + i' \in ((A')^\perp)^\perp = A', \\
      0,   & \text{otherwise.}
    \end{cases}
\]
For $i, i' \in A$, the condition $i + i' \in A'$ says that $i$ and $i'$ lie in the same coset of $A \cap A'$ in $A$. Partitioning $A$ into its $L / 2^j$ cosets modulo $A \cap A'$ puts $G_{\mathrm{row}}$ into $L / 2^j$ identical blocks of the form $L^{-1} J_{2^j}$, with $J_{2^j}$ the $2^j \times 2^j$ all-ones matrix. Hence $G_{\mathrm{row}}$ has a single nonzero eigenvalue $2^j / L$ of multiplicity $L / 2^j$, giving
\[
  \bigl\|\Pi^{\comp}_{x+A} \Pi^{\Four}_{z+(A')^\perp}\bigr\|
  = \|G_{\mathrm{row}}\|^{1/2}
  = \sqrt{\frac{2^j}{L}}
  = \sqrt{\frac{|A \cap A'|}{L}}.
\]
The lower bound follows from $|A \cap A'| \ge 1$. For the upper bound we use $\E_{A'} |A \cap A'| = 2L/(L+1)$ from Section~\ref{sec:full} and concavity of the square root:
\[
  L^{-1/2} \le \E_{A'} \sqrt{\frac{|A \cap A'|}{L}} \le \left(\E_{A'} \frac{|A \cap A'|}{L}\right)^{1/2} = \sqrt{\frac{2}{L + 1}}.
\]
Both endpoints have order $\Theta(L^{-1/2}) = \Theta(2^{-n/4})$. Thus the average of these norms gives exponent $1/4$ per qubit, even with the exact intersection distribution.
\end{proof}

\subsection{The common eigenbasis of the two-copy frames}
\label{sec:frame-sdp}

The second relaxation tests whether two copies carry the same basis label. We sum over the labels and average only over the question:
\[
  F_A := \sum_{x \in G/A,\, z \in G/A^\perp} \bigl(\ketbra{A_{x,z}}{A_{x,z}}\bigr)^{\otimes 2},
  \qquad
  F := \E_A F_A.
\]
Thus $F$ includes all $D$ labels $(x,z)$; averaging over labels as well would give $F/D$. The key to the spectrum is that each basis diagonalizes a different subgroup of the same Pauli operators.

\begin{proof}[Proof of Proposition~\ref{prop:obstructions}(2)]
For $(a, b) \in G^2$ define
\[
  \ket{w_{a,b}} := D^{-1/2} \sum_{i \in G} (-1)^{b \cdot i} \ket{i + a} \otimes \ket{i},
\]
the normalized vectorization of $X^a Z^b$. Distinct shifts $a$ have disjoint support, and for fixed shift the characters indexed by $b$ are orthogonal. Thus the $D^2$ vectors $\{\ket{w_{a,b}} : (a,b) \in G^2\}$ form an orthonormal basis of $\Cfield^D \otimes \Cfield^D$.

Fix an $h$-plane $A \le G$. If $a \in A$ and $b \in A^\perp$, every $\ket{A_{x,z}}$ is an eigenvector of $X^a Z^b$:
\[
  X^a Z^b \ket{A_{x,z}}
  = L^{-1/2} \sum_{v \in A} (-1)^{v \cdot z + b \cdot (v + x)} \ket{v + x + a}
  = (-1)^{b \cdot x + a \cdot z} \ket{A_{x,z}},
\]
since $b \cdot v = 0$ and $(v+a) \cdot z = v \cdot z + a \cdot z$. The $D$ Hilbert--Schmidt orthogonal unitaries $\{X^a Z^b : a \in A,\, b \in A^\perp\}$ therefore span the $D$-dimensional algebra of matrices diagonal in the basis $\{\ket{A_{x,z}}\}$.

Here the reality of $\ket{A_{x,z}}$ matters. Vectorization sends $\ketbra{A_{x,z}}{A_{x,z}}$ to $\ket{A_{x,z}} \otimes \ket{A_{x,z}}$, with no complex conjugation needed in the second slot. As vectorization preserves Hilbert--Schmidt inner products, $F_A$ projects onto the span of $\{\ket{w_{a,b}} : a \in A,\, b \in A^\perp\}$, so
\[
  F_A = \sum_{a \in A,\, b \in A^\perp} \ketbra{w_{a,b}}{w_{a,b}}.
\]
The projections $\{F_A\}$ are diagonal in the same basis $\{\ket{w_{a,b}}\}$. Averaging their diagonal entries shows that $F = \E_A F_A$ acts on $\ket{w_{a,b}}$ with eigenvalue $\Pr_A[a \in A \text{ and } b \in A^\perp]$.

There are four cases, recorded in Table~\ref{tab:frame-spec}:
\begin{itemize}
  \item If $a = b = 0$, the event holds with probability $1$ (multiplicity $1$).
  \item If exactly one of $a, b$ is nonzero, by symmetry between $A$ and $A^\perp$ the probability is
  \[
    u := \frac{L - 1}{D - 1} = \frac{1}{L + 1},
  \]
  with multiplicity $2(D - 1)$.
  \item If $a \ne 0$, $b \ne 0$, and $a \cdot b = 0$, then $a \in A$ holds with probability $u$; conditioned on $a \in A$, the orthogonal complement $A^\perp$ is a uniformly random $h$-plane inside the $(n-1)$-dimensional hyperplane $a^\perp$, so the nonzero vector $b \in a^\perp$ belongs to $A^\perp$ with conditional probability $(L - 1)/(D/2 - 1)$. Hence the joint probability is
  \[
    v := u \frac{L - 1}{D/2 - 1} = \frac{L - 1}{(L + 1)(D/2 - 1)},
  \]
  with multiplicity $(D - 1)(D/2 - 1)$ (note that this class includes $a = b$ whenever $a$ has even Hamming weight, and when $n = 2$ we have $u = v = 1/3$).
  \item If $a \cdot b = 1$, then $a \in A$ and $b \in A^\perp$ are mutually incompatible, giving eigenvalue $0$ with multiplicity $(D - 1)D/2$.
\end{itemize}

\begin{table}[t]
\centering
\small
\caption{Exact spectrum of the averaged two-copy frame $F = \E_A F_A$ in the vectorized Pauli basis $\{\ket{w_{a,b}}\}$. When $n = 2$ ($L = 2, D = 4$), $u = v = 1/3$ merge into a single eigenspace of dimension $9$.}
\label{tab:frame-spec}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}L{5.6cm} r r@{}}
\toprule
Label class $(a,b) \in G^2$ & Eigenvalue of $F$ & Multiplicity \\
\midrule
$a = b = 0$ & $1$ & $1$ \\
Exactly one of $a, b$ nonzero & $u = \frac{1}{L+1}$ & $2(D - 1)$ \\
$a \ne 0$, $b \ne 0$, $a \cdot b = 0$ & $v = \frac{L-1}{(L+1)(D/2-1)}$ & $(D - 1)(D/2 - 1)$ \\
$a \cdot b = 1$ & $0$ & $(D - 1)D/2$ \\
\bottomrule
\end{tabular}
\end{table}

For integer orders the spectrum gives the exact trace moments
\[
  \Tr F^s = 1 + 2(D - 1) u^s + (D - 1)(D/2 - 1) v^s \qquad (s \ge 1),
\]
which also have a counting interpretation. Since the projections commute, their product projects onto the common range, of dimension $\operatorname{rank}(F_{A_1} \cdots F_{A_s}) = |\bigcap_{r=1}^s A_r| \cdot |\bigcap_{r=1}^s A_r^\perp| = 2^{\dim \bigcap_r A_r + n - \dim \sum_r A_r}$. Averaging over independent uniform $h$-planes $A_1, \dots, A_s$ gives the displayed moment; in particular $\Tr F = D$.

The primal problem $\max\{\Tr(F \rho) : \rho \succeq 0,\, \Tr \rho = 1\}$ and its dual $\min\{t : t I \succeq F\}$ now have explicit optimizers. Indeed, $0 \preceq F \preceq I$ and $F \ket{w_{0,0}} = \ket{w_{0,0}}$, so the maximally entangled projector $P = \ketbra{w_{0,0}}{w_{0,0}}$ and the scalar $t = 1$ certify value $1$. The two marginals of $P$ are $I/D$, hence imposing $\Tr_1(\rho) = \Tr_2(\rho) = I/D$ still gives $1$. Every Schatten-$s$ norm of $F$ is at least $1$; the limit $\lim_{s \to \infty} (\Tr F^s)^{1/s}$ is $1$ as well.

On the range of $I - P$ the largest eigenvalue is the axis eigenvalue, since $0 \le v \le u$. Any axis vector $\ket{w_{a,0}}$ with $a \ne 0$ attains $u = 1/(L+1)$, and $u(I - P) \succeq F - P$ is the matching dual certificate.
\end{proof}

\begin{remark}[Symmetry decomposition of the two-copy space]
\label{rem:symmetry}
Under the two-copy action of the group generated by real Paulis $(X^c Z^d)^{\otimes 2}$ and linear coordinate changes $S \in \mathrm{GL}(n, \Ftwo)$ acting via $(a, b) \mapsto (Sa, S^{-\T} b)$, the five label orbits---$(0,0)$, the two punctured axes $(a,0)$ and $(0,b)$, the isotropic off-axis pairs ($a,b \ne 0$, $a \cdot b = 0$), and the non-isotropic pairs ($a \cdot b = 1$)---span precisely the irreducible invariant subspaces. Indeed, $(X^c Z^d)^{\otimes 2}$ implements Pauli conjugation under vectorization and acts on $\ket{w_{a,b}}$ by the character $(-1)^{a \cdot d + b \cdot c}$, which separates all $D^2$ lines by nondegeneracy of the symplectic pairing, so any invariant subspace is spanned by a union of basis lines $\ket{w_{a,b}}$. On each orbit, $\mathrm{GL}(n, \Ftwo)$ acts transitively (for $a,b \ne 0$ with $a \cdot b = 0$, complete $a$ to a basis of $b^\perp$ and extend by any vector $w$ with $w \cdot b = 1$; for $a \cdot b = 1$, extend a basis of $b^\perp$ directly by $a$). Adjoining the simultaneous Fourier transform $H^{\otimes 2n}$ exchanges the two axes without requiring the full symplectic group.
\end{remark}

Table~\ref{tab:small-cases} collects the exact plane counts, intersection histograms, frame eigenvalues, and full-search values for $n = 2, 4, 6$.

\begin{table}[t]
\centering
\small
\caption{Exact combinatorial, frame-spectrum, and full-search invariants for $n = 2, 4, 6$.}
\label{tab:small-cases}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rr L{3.1cm} rrr@{}}
\toprule
$n$ & Planes $\gbin{n}{h}$ & Intersection counts ($j = 0, \dots, h$) & $u$ & $v$ & Exact $p_{\full}$ \\
\midrule
$2$ & $3$    & $2,\, 1$              & $1/3$ & $1/3$   & $2/3$ \\
$4$ & $35$   & $16,\, 18,\, 1$       & $1/5$ & $3/35$  & $2/5$ \\
$6$ & $1395$ & $512,\, 784,\, 98,\, 1$ & $1/9$ & $7/279$ & $2/9$ \\
\bottomrule
\end{tabular}
\end{table}

\newpage
\section{Finite Checks and Open Questions}
\label{sec:verification}

A finite calculation can detect an incorrect product order or a missing normalization. The script \texttt{verify.py} uses the Python standard library and exact integer and rational arithmetic for the following checks at $n \in \{2, 4, 6\}$ and selected scalar tests through $n = 8192$:
\begin{itemize}
  \item Enumeration of all balanced $h$-planes ($3$, $35$, and $1395$) in reduced row-echelon form, verification of the intersection formula~\eqref{eq:inter-count} for every reference dimension $0 \le d \le n$, normalized mean intersection $\E_{A'}|A \cap A'|/L = 2/(L+1)$, fixed-half classical probability $2/(L(L+1))$, and the scalar comparison in~\eqref{eq:moment-exact-and-union}.
  \item For Proposition~\ref{prop:full}, completeness $\sum_{a,b} N_{a,b} = I_D$ and winning probability $2/(L+1)$ for all $12$ instances $(A,x,z)$ at $n = 2$ and all $560$ instances at $n = 4$. For the $1395$ planes at $n = 6$ the script checks the squared seed overlap at $(x,z)=(0,0)$.
  \item Walsh diagonalization of the two-copy frame $F$, verification of the eigenvalues, multiplicities, spectral SDP bounds, trace moments $\Tr F^s$ for $1 \le s \le 9$, and the nonzero cross-coset row-Gram eigenvalue $2^j/L$ corresponding to singular value $\sqrt{2^j/L}$.
  \item Noncommuting ordered moment checks comparing direct summation against the partial-syndrome transition product $J_1 \cdots J_k$ through order $\min(n+1, 4)$ for $n = 2, 4, 6$, plus an order-$5$ complex Hermitian noncommuting check over all $35$ planes at $n = 4$ ($T_5 = 29/256$).
  \item Two primal/dual witnesses per dimension $n \in \{2, 4, 6\}$ for~\eqref{eq:threshold-obj}, with thresholds $S = 0$ and $S = I$ before normalization. The examples include noncommuting $P_i$ and zero eigenvalues. The checks cover the Moore--Penrose factorization, both marginal dominations, and Parseval's identity.
  \item Exact rational evaluations of $T_k$ at selected sizes through $n = 512$ and integer checks of the $-h + \sqrt{h} + 5$ envelope at selected sizes through $n = 8192$.
\end{itemize}
These checks test individual identities and witnesses. The bounds uniform in the local dimensions rest on the arguments in Sections~\ref{sec:reduction}--\ref{sec:obstructions}.

\paragraph{Beyond the balanced exponent.}
Coset states arose in unclonable cryptography~\cite{CLLZ21}. The $1/2$ redundancy exponent for arbitrary-message unclonable encryption concerns a different experiment. Bhattacharyya, Broadbent, and Culf~\cite{BBC26} use Clifford ensembles; Peng and Wu~\cite{PW27} obtain key length $2n-1$ for arbitrarily many commuting receivers. Neither result is needed for the coset game.

For complementary search the remaining gap is in the sublinear term. Can $\sqrt{n/2} + 5$ in~\eqref{eq:explicit-exp} be reduced to $O(\log n)$ or even $O(1)$? The first improvement would bound the ratio of $p_{\comp}$ to $p_{\full} = 2/(2^{n/2}+1)$ by a polynomial; the second would bound it by a constant. A separate question is whether the same splitting and moment argument gives the optimal entangled exponent for the unbalanced $(n,k)$ games of~\cite{SS25} at every rate $k/n \in (0,1)$.

\subsection*{Lean~4 formalization}

A companion Lean~4.35.0 archive, \texttt{BalancedCosetMonogamyHalf.tar.gz}, formalizes all eight numbered results in the manuscript (\texttt{main\_theorem} in namespace \texttt{BalancedCosetMonogamyHalf}, accompanied by finite non-vacuity checks in \texttt{nonVacuity}) in the finite-dimensional Kraus and POVM model. The two suprema quantify over all finite output spaces, finite trace-preserving Kraus families, and question-dependent local POVMs; the separate analytic passage to infinite-dimensional spaces and abstract CPTP representation remain outside the formalization. All modules compile under standard Lean~4 axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}) and are independently checked by an external kernel verifier; exact statement mappings, scope boundaries, and replay commands are recorded in \texttt{SCOPE.md} and \texttt{verification.json} inside the archive.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the theoretical framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, Lean~4 formalization, verification scripting, and manuscript preparation.

\end{document}